\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.6cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Exact anisotropic Hausdorff dimensions of generic orthogonal projections},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Parabolic metric, Hausdorff dimension, orthogonal projections, energy}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Anisotropic dimension of orthogonal projections]{Exact anisotropic Hausdorff dimensions of generic orthogonal projections}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 3pt
    {\scriptsize Y.\,Peng: \url{https://orcid.org/0009-0005-6237-0079}\quad H.\,Tang: \url{https://orcid.org/0009-0005-6434-6734}\quad Z.\,Zheng: \url{https://orcid.org/0009-0002-0864-5009}\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\begin{document}
\begin{abstract}
For every fixed Borel set of Euclidean Hausdorff dimension $a$ in $\mathbb R^n\times\mathbb R$, its generic orthogonal projection onto an $m$-plane has Hausdorff dimension $\min\{ba,a+b-1,m+b-1\}$ for the metric $d_b((x,t),(y,u))=(|x-y|^b+|t-u|)^{1/b}$, for all $b>1$ and $1\le m\le n$. In particular the parabolic case $b=2$ gives nondecrease below the full target dimension and the sharp uniform parabolic-to-Euclidean dimension ratio $1+1/m$; we also prove energy transfer and a critical logarithmic obstruction.
\end{abstract}
\maketitle

\section{Introduction}
The classical projection theorem, initiated by Marstrand \cite{Marstrand1954} and extended to higher-dimensional planes by Mattila \cite{Mattila1975}, states that the Euclidean Hausdorff dimension of the orthogonal image of a fixed Borel set of dimension $a$ is generically $\min\{a,m\}$. Its significance is that ambient sets with very different local geometry share the same almost-everywhere projection law. Parabolic geometry introduces a second scale: the time coordinate has weight two relative to the spatial coordinates. The ordinary orthogonal map mixes these coordinates, whereas the metric treats them differently; consequently the Euclidean theorem alone cannot determine the parabolic dimension of its image.

Harris and Mattila \cite[Theorems~1.2--1.3]{HM} study ordinary Euclidean orthogonal projections with Hausdorff dimension computed in the parabolic metric. They establish the dimension nondecrease property in the ambient case $n=2$ and in every dimension when the input parabolic dimension is at most two, and obtain positive Euclidean measure above the target parabolic dimension. After Theorem~1.3 they conjecture that nondecrease should hold for every $1\le m\le n$ when the input parabolic dimension is at most $m+1$. The same question is recorded in Mattila's survey \cite[Section~5]{Mattila}; Remark~5.4 of \cite{HM} also asks for a sharp dimension ratio. We give the exact generic dimension formula including nonquadratic anisotropy.

Write points as $(x,t)\in\mathbb R^n\times\mathbb R$, and let $b>1$. The metric
\[
 d_b((x,t),(y,u))=(|x-y|^b+|t-u|)^{1/b}
\]
defines a metric on $\mathbb R^n\times\mathbb R$ as the $\ell^b$ combination of $|x-y|$ and $|t-u|^{1/b}$. It is uniformly comparable to $\max\{|x-y|,|t-u|^{1/b}\}$. Write $\dim_b$ and $\dim_E$ for Hausdorff dimensions in this metric and in Euclidean distance. For $1\le m\le n$ set $D=m+b-1$, let $G(n+1,m)$ carry its orthogonally invariant probability, and let $P_V$ be Euclidean orthogonal projection onto $V$.
The precise question is whether the dimension of the image can be recovered from the Euclidean dimension $a$ alone, uniformly over the metric exponents $b>1$. The two rates associated with horizontal and time directions enter the answer through distinct regimes, together with saturation at the dimension of the projected plane. Our result identifies all three regimes, and the energy statements below distinguish the dimension conclusion from the stronger analytic problem of controlling image measures.

\begin{theorem}\label{thm:main}
For each fixed Borel set $A\subset\mathbb R^{n+1}$ with $a=\dim_E A$, for almost every $V\in G(n+1,m)$,
\[
 \dim_b(P_VA)=\min\{ba,a+b-1,D\}.
\]
In particular $\dim_b(P_VA)\ge\dim_b A$ if $\dim_b A\le D$. For nonzero $a\le m$ and $b=2$, the ratio $\dim_2(P_V A)/\dim_E(P_V A)$ equals $2$ if $a\le1$ and $1+1/a$ if $a>1$. The best universal lower ratio in this range is $1+1/m$.
\end{theorem}
Here the null set of exceptional $m$-planes may depend on $A$.

For a finite positive Borel measure $\mu$ write
\[
 I_s^b(\mu)=\iint d_b(z,z')^{-s}d\mu(z)d\mu(z'),\qquad
 I_\alpha^E(\mu)=\iint |z-z'|^{-\alpha}d\mu(z)d\mu(z').
\]
We prove the following strengthened energy bounds on explicit parameter blocks covering almost all planes.
\begin{theorem}\label{thm:energy}
Let $\mu$ be supported in a set of Euclidean diameter at most one. On every block specified in Section~2, with its normalized parameter probability $\Prob $, for $0<s<D$ and $s\ne b$,
\[
 \E  I_s^b((P_V)_\#\mu)\le C_s I_s^b(\mu).
\]
If $I_D^b(\mu)<\infty$, almost every projected measure has a density in Euclidean $L^2(V)$, with the expected squared norm bounded by $C I_D^b(\mu)$. For $m\ge2$ the intermediate exponent $s=b$ cannot in general satisfy the same-index inequality without a loss: on the block $1/2\le|v|\le2$, there are probability measures $\mu_\delta$ with input energy $O(\log(2/\delta))$ and average output energy bounded below by $c\log^2(1/\delta)$ for small $\delta>0$.
\end{theorem}

Section 2 develops the two-scale projection estimate. Section 3 compares close pairs using a randomly shifted anisotropic grid and derives energy transfer. Section 4 proves the density and dimension conclusions, and Section 5 establishes the logarithmic obstruction.

\section{The projection family and two projection scales}
Let $H=\mathbb R^n\times\{0\}$. Following the parametrization in \cite[Section~5]{HM}, except on lower-dimensional Grassmann submanifolds each $m$-plane can be written uniquely as
\[
 V=(W\times\{0\})\oplus\mathbb R(v,1),\qquad
 W\in G(n,m-1),\quad v\in W^\perp\subset\mathbb R^n,\quad 0<|v|<\infty.
\]
Indeed $W=V\cap H$ and the complementary line is determined by the projection of the time unit vector onto $V$: the time component of this projection is nonzero unless $V\subset H$, and division by it gives $(v,1)$. Its spatial part is perpendicular to $W$, since the projection is perpendicular to $V\cap H$. The zero vector case $v=0$ corresponds to a plane containing the time axis. Both excluded plane families have Grassmann dimension strictly smaller than the full manifold for $1\le m\le n$. These coordinates are smooth on the nonhorizontal open set (locally trivialize the orthogonal complement bundle), with smooth inverse as described.

Fix any $0<\lambda<\Lambda<\infty$. The block probability first chooses $W$ with invariant probability on $G(n,m-1)$ and then chooses $v$ with normalized Lebesgue measure on $\lambda\le|v|\le\Lambda$ in $W^\perp$. Both this measure and invariant Grassmann measure have positive smooth local densities in the bundle coordinates, with equivalent null sets; the density ratios are bounded on the compact block, using finitely many charts. The boundary spheres $\{|v|=\lambda\}$ and $\{|v|=\Lambda\}$ have measure zero, and countably many such blocks cover the full-measure set of nondegenerate $m$-planes. If $m=1$ the Grassmannian for $W$ is a singleton. Marginally, ignoring $W$, rotational invariance gives uniform direction for $v$, and its radial distribution has density proportional to $r^{n-m}$, since $\dim W^\perp=n-m+1$. Consequently, the marginal law of $v$ has density comparable to $1$ with respect to $n$-dimensional Lebesgue measure on $\{\lambda\le|v|\le\Lambda\}$, with constants depending only on $n,m,\lambda,\Lambda$.

For a difference vector $(x,t)$ set $\rho=(|x|^2+t^2)^{1/2}$ and write
\[
 P_V(x,t)=(P_Wx+\sigma v,\sigma),\qquad
 \sigma=\frac{t+\langle v,x\rangle}{1+|v|^2}.
\]
Because $v\perp W$, the event $d_b(P_V(x,t),0)\le h$ implies $|P_Wx|\le h$ and $|t+\langle v,x\rangle|\le C h^b$ uniformly on the block.
\begin{lemma}\label{lem:small}
For $0<\rho\le1$ and $0<h\le1$,
\[
 \Prob \{d_b(P_V(x,t),0)\le h\}
 \le C\min(1,h/\rho)^{m-1}\min(1,h^b/\rho).
\]
\end{lemma}
\begin{proof}
If $h^b\ge c_0\rho$ for a fixed small positive $c_0$, both factors are bounded below by fixed positive constants because $h\ge h^b$, so the trivial probability bound suffices. Otherwise, the second necessary condition above implies
\[
 \rho\le |x|+|t|\le(1+\Lambda)|x|+Ch^b,
\]
so, taking $c_0$ sufficiently small, $|x|\ge c_1\rho$ unless the event is empty.

If $h\ge c_1\rho/2$, drop the first condition and use the marginal density of $v$ on the full annulus. The strip $|t+\langle v,x\rangle|\le Ch^b$ has width at most $C h^b/|x|$ in the direction of $x$; its perpendicular cross-sectional volume in the fixed annulus is uniformly bounded. Therefore its probability is at most $C h^b/\rho$, and the first factor in the desired estimate is comparable to one.

In the remaining case $h<c_1\rho/2$, the probability over $W$ of $|P_Wx|\le h$ is at most $C(h/\rho)^{m-1}$. Indeed an invariant $W$ is a rotation of a fixed $(m-1)$-plane, so the event asks that the first $m-1$ coordinates of a unit sphere point have length at most $h/|x|\le1/2$; their joint density is bounded near zero since $m-1<n$. For $m=1$ there is no condition. On this event $|P_{W^\perp}x|\ge(|x|^2-h^2)^{1/2}\ge c\rho$. Fix such a $W$. The same strip estimate now in $W^\perp$, with its normalized annulus measure, gives conditional probability at most $C h^b/\rho$, including dimension one where the strip is an interval. Integrating over $W$ yields the desired bound.
\end{proof}

\section{Energy estimates and close-pair comparison}
For $0<s<D$ the layer-cake identity for a positive distance is $d^{-s}=s\int_d^\infty h^{-s-1}dh$. Apply Lemma~\ref{lem:small} over $0<h\le1$ and the trivial bound beyond one. The critical scales for $0<\rho\le1$ are $h=\rho$ and $h=\rho^{1/b}$. The first part is bounded by
\[
 C\rho^{-m}\int_0^\rho h^{m+b-2-s}dh=C_s\rho^{b-1-s},
\]
since $s<D$. The second part is $C_s\rho^{-1}\int_\rho^{\rho^{1/b}}h^{b-1-s}dh$ and the third bounded by $C_s\rho^{-s/b}$. If $s<b$, the second is at most $C_s\rho^{-s/b}$ and $b-1-s>-s/b$ for $s<b$, so the first has no greater singularity. If $s>b$, the second is bounded by $C_s\rho^{-(s-b+1)}$ and $s-b+1>s/b$, so the third is no larger. At $s=b$ the second is $C\rho^{-1}\log(1/\rho)$. Tonelli thus gives
\begin{equation}\label{eq:average}
 \E  I_s^b((P_V)_\#\mu)\le C_s
 \begin{cases}
 I_{s/b}^E(\mu),&s<b,\\
 \displaystyle\iint\rho^{-1}\log(2/\rho)\,d\mu\,d\mu,&s=b,\\
 I_{s-b+1}^E(\mu),&s>b .
 \end{cases}
\end{equation}
Whenever the right-hand side is finite, $\mu$ is nonatomic and the diagonal has $(\mu\times\mu)$-measure zero. The middle case $s=b$ arises only when $b<D$, that is, $m\ge2$.

If $s<b$, use $d_b^b=|\Delta x|^b+|\Delta t|\le2\rho$ for $\rho\le1$ to bound $I_{s/b}^E\le C_s I_s^b$. For the larger exponents a counting comparison is needed.
\begin{lemma}\label{lem:pair}
For $0<r\le1$ and a finite positive measure,
\[
 (\mu\times\mu)\{\rho\le r\}
 \le C r^{1-b}(\mu\times\mu)\{d_b\le C_{n,b}r\}.
\]
In particular for support diameter at most one and every $q>0$,
$I_q^E(\mu)\le C_q I_{q+b-1}^b(\mu)$.
\end{lemma}
\begin{proof}
Partition space into congruent rectangles of side lengths $2r$ in the $n$ horizontal coordinates and $2r^b$ in time, translating the partition uniformly in a fundamental rectangle. The probability that two points at difference $(X,T)$ are in the same rectangle is
\[
 K_r(X,T)=\prod_{j=1}^n(1-|X_j|/(2r))_+(1-|T|/(2r^b))_+ .
\]
This follows because in each independent coordinate the grid origin can lie in an interval of relative length $1-|\Delta|/(\text{side length})$ when the difference is smaller than the side, and otherwise there is no favorable origin.

For fixed shift $v_0$ in time let $\mu'$ be the translate of $\mu$ by $v_0$. In the same random grid, take the vectors of masses of $\mu,\mu'$ in the cells. Their expected inner product is at most the geometric mean of their expected squared norms by Cauchy--Schwarz in the product of grid-parameter and cell counting measures. The two expected squared norms agree because the grid origin is uniform modulo its fundamental rectangle. Hence
\[
 \iint K_r(\Delta x,\Delta t-v_0)\,d\mu\,d\mu
 \le\iint K_r(\Delta x,\Delta t)\,d\mu\,d\mu .
\]
Cover $[-r,r]$ by intervals of radius $r^b$ with $O(r^{1-b})$ centers $v_0$. Whenever $|\Delta x|\le r$ and $|\Delta t|\le r$, at least one shifted kernel is at least $2^{-n-1}$. Sum the shifted inequalities. The unshifted kernel vanishes unless $d_b\le C_{n,b}r$, since each horizontal coordinate is bounded by $2r$ and time by $2r^b$. This proves the close-pair comparison.

Multiply it at $r=2^{-j}$, $j\ge0$, by $2^{jq}$ and sum. For $0<\rho\le1$ the sum of $2^{jq}$ over scales with $\rho\le2^{-j}$ is comparable to $\rho^{-q}$, while the corresponding output sum with power $q+b-1>0$ is bounded by $C d_b^{-(q+b-1)}$. This follows by summing the finite geometric progression up to the largest admissible index. Integrating against $\mu\times\mu$ and applying monotone convergence gives $I_q^E(\mu)\le C_q I_{q+b-1}^b(\mu)$.
\end{proof}
\begin{proof}[Proof of the energy bound in Theorem~\ref{thm:energy}]
For $s<b$ combine \eqref{eq:average} with the pointwise comparison above. For $s>b$, take $q=s-b+1>0$ in Lemma~\ref{lem:pair} and combine with \eqref{eq:average}.
\end{proof}

\section{Critical density and dimension equality}
\begin{proof}[Proof of the density bound in Theorem~\ref{thm:energy}]
At $D=m+b-1$ the two factors in Lemma~\ref{lem:small}, with minima dropped, imply
\[
 \E \big((P_V)_\#\mu\times(P_V)_\#\mu\big)\{d_b\le h\}
 \le Ch^D I_m^E(\mu)\le Ch^D I_D^b(\mu)
\]
by Lemma~\ref{lem:pair}. The latter applies also when $m=1$ and $D=b$. In coordinates $(w,\sigma)$ in $V$, where $w\in W$ and the point is $(w+\sigma v,\sigma)$, the distance at scales at most one is uniformly comparable on the block to $\max(|\Delta w|,|\Delta\sigma|^{1/b})$. This follows from orthogonality, $|v|\le\Lambda$, and $|\sigma|\le |\sigma|^{1/b}$ for $|\sigma|\le1$. Euclidean volume in these coordinates has constant Jacobian $(1+|v|^2)^{1/2}$, bounded above and below.

Identify $W$ with $\mathbb R^{m-1}$ via a measurable orthonormal basis, which may be chosen on countably many coordinate charts. For $0<h\le1$, set $Q_h=[0,h]^{m-1}\times[0,h^b]$ and $K_h=h^{-D}\mathbf{1}_{Q_h}$. For the coordinate projected measure $\nu$,
\[
 \|\nu*K_h\|_{L^2}^2=h^{-2D}\iint |Q_h\cap(Q_h+z-z')|\,d\nu(z)\,d\nu(z').
\]
The overlap is at most $h^D$. If nonempty, then $|\Delta w|\le\sqrt{m-1}h$ and $|\Delta\sigma|\le h^b\le1$, hence $d_b\le Ch$ by the coordinate comparison. The expected squared norm is therefore at most $C I_D^b(\mu)$, uniformly for $0<h\le1$. By Fatou along any sequence $h\downarrow0$, the liminf of squared norms has finite expectation with the same bound. For each parameter of finite liminf there is a subsequence bounded in $L^2$; its weak $L^2$ limit is the original measure as a distribution because the rectangle kernels are an approximate identity. Thus the measure has an $L^2$ density and its squared norm is no larger than the liminf by weak lower semicontinuity. Multiplying by the uniformly controlled volume Jacobian proves the density statement of Theorem~\ref{thm:energy}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:main}]

We next prove the dimension upper bound. For any Borel set $A$, cover it by Euclidean balls of diameters $0<\rho\le1$. Since Euclidean projections are 1-Lipschitz, each image is contained in a Euclidean ball of comparable radius. Its $d_b$ diameter is $O(\rho^{1/b})$, giving $\dim_b(P_V A)\le b\dim_E A$. Alternatively partition its time range of length $O(\rho)$ into $O(\rho^{1-b})$ intervals of length at most $\rho^b$. Each resulting horizontal-time piece has $d_b$ diameter $O(\rho)$. Thus every cover with small Euclidean $q$-content gives $d_b$ content at exponent $q+b-1$ bounded by a constant times that Euclidean content; take $q\downarrow a$ for the second upper bound. These arguments also yield $\dim_b A\le\min(ba,a+b-1)$ in the original space. Finally the target coordinates just described allow any bounded portion of a nonhorizontal plane to be covered by $O(h^{-D})$ rectangles of $d_b$ diameter $O(h)$; exhausting the plane by countably many bounded pieces yields $\dim_b(P_V A)\le D$.

For the lower bound let $s$ be strictly below $\min(ba,a+b-1,D)$ with $s>0$ and $s\ne b$. If $s<b$ then $s/b<a$; if $s>b$ then $s-b+1<a$. The Euclidean Frostman energy criterion supplies a nonzero finite positive measure supported on a compact subset of $A$ of diameter at most one and with finite Euclidean energy of the corresponding exponent. To ensure the diameter condition if needed, first restrict $A$ to one of countably many small Euclidean balls where its dimension remains above the needed exponent; dimension is countably stable. Formula \eqref{eq:average} gives finite $I_s^b$ for almost every projection on each block. The metric Frostman energy criterion gives $\dim_b(P_V A)\ge s$. The standard metric Frostman energy criterion applies in this locally compact complete anisotropic space; the nested rectangular grids of side lengths $2^{-j}$ and $2^{-\lceil bj\rceil}$ have comparable ball covers (cf. \cite[Section~2]{HM}). Countably many exponents approaching the minimum and countably many parameter blocks give the asserted equality for almost every plane. If the minimum is zero, nonnegativity of Hausdorff dimension proves equality directly (with $\dim_b\emptyset=0$).

When $\dim_b A\le D$, combining the ambient bound $\dim_b A\le\min\{ba,a+b-1\}$ with the dimension formula gives $\dim_b(P_VA)\ge\dim_b A$ for almost every $V$. For $b=2$ and $0<a\le m$, ordinary Marstrand--Mattila projection (as stated in \cite[Theorem~1.1]{HM}) gives $\dim_E(P_VA)=a$ generically. The minimum formula then reduces to $2a$ for $a\le1$ and $a+1$ for $1<a\le m$, since each is at most $m+1$ in its range. Dividing gives the ratios. At $a=m$ the ratio $1+1/m$ is attained by an $m$-dimensional Euclidean disk, and $1+1/a$ is decreasing in $a$. Therefore this ratio is sharp uniformly. This also clarifies an example in \cite[Remark~5.4]{HM}: a horizontal line segment lying in a nonhorizontal $m$-plane ($m\ge2$) may have dimension one originally and generic parabolic image dimension two. Sharpness follows already from a full-dimensional Euclidean disk.
\end{proof}

\section{Logarithmic loss at the intermediate exponent}
\begin{proof}[Proof of the logarithmic obstruction in Theorem~\ref{thm:energy}]
Assume $m\ge2$ and the block $1/2\le|v|\le2$. Let $0<\delta<1/16$, and let $\mu_\delta$ be the law of $(t e_1+\delta U,t)$, where $t$ is uniform on $[0,1/4]$, and $U$ is uniform on the horizontal unit ball independently of $t$. Its support diameter is less than one for these $\delta$. We prove
\[
 I_b^b(\mu_\delta)\le C\log(2/\delta),\qquad
 \E  I_b^b((P_V)_\#\mu_\delta)\ge c\log^2(1/\delta).
\]
Write $u=|t-t'|$ for the difference of independent times. Its density is uniformly bounded and has a positive lower bound on $[0,1/8]$ by the convolution formula for the difference of two uniforms. The input integrand is $(|\Delta x|^b+u)^{-1}$. For $u>\delta^b$ use the bound $u^{-1}$, giving the logarithmic upper bound. For $0\le u\le\delta^b$, let $u=\delta^b a$ and $z=\Delta x/\delta$. Conditionally on the times, $z$ has bounded density with support in a fixed ball because $U-U'$ has bounded compactly supported density and the shift $ue_1/\delta$ has magnitude at most $\delta^{b-1}$. The Jacobian $du=\delta^b\,da$ cancels $\delta^{-b}$ in the kernel, leaving at most a fixed multiple of
\[
 \int_{|z|\le3}\int_0^1\frac{da\,dz}{|z|^b+a}<\infty.
\]
Indeed the inner integral grows at most logarithmically near $z=0$, which is integrable in every positive dimension.

For the lower output estimate restrict to $32\delta\le u\le1/8$ and orient the difference so that its time component is $u>0$. Then $|x/u-e_1|\le1/16$. Euclidean contraction of $P_V$ bounds its horizontal size by $C u$, and the time-coordinate formula from Section~2 gives
\[
 d_b(P_V(x,u),0)^b\le C_b u^b+|u+\langle v,x\rangle|.
\]
On the block in question the marginal distribution of $v$ has a density bounded below throughout its annulus. The scalar $z_0=1+\langle v,x/u\rangle$ has density bounded below on $|z_0|\le1/8$. Indeed $n\ge m\ge2$ and $|x/u|\in[15/16,17/16]$, so its level hyperplanes have distances
\[
 \frac{|z_0-1|}{|x/u|}\in[14/17,6/5]\subset(1/2,2)
\]
from the origin. Each annular slice is an $(n-1)$-dimensional disk of radius at least $8/5$. The slice-volume formula divides by $|x/u|$, giving the uniform positive density lower bound. Consequently at this fixed pair of input points,
\[
 \E  d_b(P_V(x,u),0)^{-b}
 \ge \frac c u\int_{-c_0}^{c_0}
                   \frac{dz_0}{C_b u^{b-1}+|z_0|}
 \ge \frac{c_b}{u}\log(1/u),
\]
with a constant $c_b>0$ uniform for $0<u\le1/8$. Integrating over $32\delta\le u\le1/8$, using the positive lower bound for its density, gives the squared logarithmic growth for sufficiently small $\delta$. Thus uniform same-index energy transfer fails at $s=b$ for $m\ge2$.
\end{proof}

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}